\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,geometry,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Oscillating convolution ratios on a torsion-free group},pdfauthor={Peiwei Wu and Qian Peng}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\supp}{\operatorname{supp}}

\title{Oscillating convolution ratios on a torsion-free group}
\author{Peiwei Wu\qquad Qian Peng\thanks{Corresponding author.}}
\date{December 2, 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a finitely generated torsion-free solvable group and a finitely supported real group-algebra element whose positive convolution square has an oscillating normalized coefficient. At a central element, the signed ratios have every point of the interval from minus one to one as a subsequential limit, already along even powers. Consequently the absolute ratios have the full unit interval as their set of subsequential limits. This answers a question of MSMalekan. The construction combines two lazy random walks whose return probabilities dominate one another on alternate scales. A Fourier coefficient in an additional cyclic factor detects which walk dominates. The two walks come from class-two lamp groups with different sets of allowed commutators.
\end{abstract}

\section{The ratio problem}

Write $[x]u$ for the coefficient of $x$ in a group-algebra element $u$,
write $e$ for the identity, and set $[x]u^*=\overline{[x^{-1}]u}$.
For $\alpha\ne 0$ in $\C[G]$, its convolution square $\beta=\alpha^*\alpha$
is positive as an operator on $\ell^2(G)$. Every power $\beta^n$, $n\ge1$,
is positive, so its largest coefficient in absolute value is attained at $e$.
MSMalekan asked in 2018 whether the ratios $|[g]\beta^n|/[e]\beta^n$ converge
on torsion-free groups, assuming $[e]\beta=1$, $|[g]\beta|<1$ for every
$g\ne e$, and $|\supp\alpha|\ge2$ \cite{mo}.

\begin{theorem}\label{main}
There exist a finitely generated torsion-free solvable group $G$, an element
$\alpha\in\R[G]$ with $|\supp\alpha|\ge2$, and a central element $z$ of
infinite order with the following properties. For $\beta=\alpha^*\alpha$,
\[
 [e]\beta=1,\qquad |[g]\beta|<1\quad(g\ne e).
\]
Along even powers the signed ratios $[z]\beta^{2n}/[e]\beta^{2n}$ have
cluster set $[-1,1]$. Over all powers the absolute ratios
$|[z]\beta^n|/[e]\beta^n$ have cluster set $[0,1]$.
\end{theorem}

For comparison, Avez's ratio theorem gives limit one for every group element
for symmetric, aperiodic generating probability measures on amenable
groups \cite{avez,elder}. Our group is solvable, hence amenable.
Here $\beta$ has signed coefficients, although $\alpha^*\alpha$ still
enforces operator positivity. Kozma constructed a graph on which the ratio
of the diagonal heat kernels at two vertices fails to converge \cite{kozma}.
In Theorem~\ref{main} the two coefficients belong to the same convolution
kernel on a group, and one of them is off diagonal.

Our starting point is an elementary constraint on any proposed example.
Normalized even powers change slowly (Lemma~\ref{smooth}), so their real
coefficients cannot jump repeatedly from $-1$ to $1$ without accumulating
everywhere in between. To produce the two endpoints, we put two independent
walks on different direct factors. A cyclic factor converts the relative
sizes of their return probabilities into the sign of one coefficient.
Section~\ref{sec:walks} constructs the two walks explicitly. The use of
short independent commutators to control return probabilities is motivated by
the nilpotent-by-cyclic groups of Erschler and Zheng \cite[Section~5]{ez}.

\section{From crossing return probabilities to coefficient oscillation}

Let $P\in\R[A]$ and $Q\in\R[B]$ be finitely supported symmetric probability
measures with positive holding probability. Put $p(k)=[e]P^{2k}$ and
$q(k)=[e]Q^{2k}$. These numbers lie in $(0,1]$ and decrease weakly, since
$p(k)=\|P^k\|_2^2$ and convolution by a probability is a contraction.
For $0<\delta<1$ write $[\delta n]=\lfloor\delta n\rfloor$.

\begin{proposition}\label{criterion}
Suppose there are even sequences $m_j, n_j\to\infty$ such that, for every
fixed $0<\delta<1$,
\begin{equation}\label{cross}
 (2m_j+1)\frac{q([\delta m_j])}{p(m_j)}\longrightarrow0,\qquad
 (2n_j+1)\frac{p([\delta n_j])}{q(n_j)}\longrightarrow0 .
\end{equation}
In $A\times B\times\langle z\rangle$, with $\langle z\rangle\simeq\Z$, put
\begin{equation}\label{alpha}
 \alpha_0=\tfrac12(1+z)P+\tfrac12(1-z)Q,\qquad T=\alpha_0^*\alpha_0 .
\end{equation}
Then $[z]T^{2n}/[e]T^{2n}$ has cluster set $[-1,1]$.
\end{proposition}

The two factors $1+z$ and $1-z$ have peaks at opposite characters of
$\Z$. We first compute exactly what the first Fourier coefficient records.
Set $u=(1+z)/2$ and $v=(1-z)/2$. The mixed term vanishes because
$u^*v+v^*u=0$ and $P,Q$ commute. At $z=e^{i\theta}$ we therefore have
\[
 T(\theta)=\cos^2(\theta/2)P^2+\sin^2(\theta/2)Q^2 .
\]
Define
\[
 w_{n,k}=\binom nk\int_0^{2\pi}\!
       \cos^{2k}(\theta/2)\sin^{2(n-k)}(\theta/2)\,\frac{d\theta}{2\pi}.
\]
These weights sum to one, and both endpoint weights are
$4^{-n}\binom{2n}{n}\ge(2n+1)^{-1}$. The latter inequality follows by
comparing the middle binomial coefficient with the average.
The constant coefficient and its first harmonic are
\begin{align}
 s_n=[e]T^n &=\sum_{k=0}^n w_{n,k}p(k)q(n-k),\label{srow}\\
 [z]T^n &=\sum_{k=0}^n\frac{2k-n}{n+1}\,w_{n,k}p(k)q(n-k).\label{first}
\end{align}
Indeed the first harmonic inserts $e^{-i\theta}$ in the integral. Symmetry
kills its imaginary part. Inserting
$\cos\theta=2\cos^2(\theta/2)-1$ multiplies the integral by
$2(k+1/2)/(n+1)-1$, by the beta integral recurrence.

After division by $s_n>0$, the terms in \eqref{srow} form a probability
distribution on $k$. Its mass on $k\le(1-\delta)n$ is bounded by
$(2n+1)q([\delta n])/p(n)$, using the term $k=n$ in the denominator.
The mass on $k\ge\delta n$ is bounded by $(2n+1)p([\delta n])/q(n)$
using $k=0$. Thus $k/m_j$ tends to one in probability at times $m_j$ and
$k/n_j$ tends to zero at times $n_j$. The score $(2k-n)/(n+1)$ is bounded
by one. Its expectation in \eqref{first} tends to $1$ and $-1$ on the
respective sequences.

\begin{lemma}\label{smooth}
Let $T\ne0$ be a positive bounded convolution operator in the group von
Neumann algebra and put $s_n=[e]T^n$. For each $g$ the consecutive
differences of $[g]T^{2n}/s_{2n}$ tend to zero.
\end{lemma}
\begin{proof}
Rescale $T$ to have norm at most one. The diagonal coefficient is the
canonical trace. The $s_n$ are positive by faithfulness, and
$s_n^2\le s_{n-1}s_{n+1}$ by Cauchy--Schwarz for the spectral measure
at $\delta_e$. Hence $s_{n+1}/s_n$ increases to a limit in $(0,1]$.
Writing $v_n=T^n\delta_e/\sqrt{s_{2n}}$ gives
\[
 \langle v_n,v_{n+1}\rangle
 =\frac{s_{2n+1}}{\sqrt{s_{2n}s_{2n+2}}}
 =\sqrt{\frac{s_{2n+1}/s_{2n}}{s_{2n+2}/s_{2n+1}}}\longrightarrow1.
\]
Consequently $\|v_{n+1}-v_n\|_2\to0$. The normalized coefficient is a
matrix coefficient of translation on $v_n$: take the right translation
carrying $\delta_e$ to $\delta_g$, which commutes with left convolution.
Changing one unit vector $v_n$ to the next changes this coefficient by at
most $2\|v_{n+1}-v_n\|_2$.
\end{proof}
To finish Proposition~\ref{criterion}, the normalized coefficients are real
and bounded by one. Given $-1<x<1$ and $\varepsilon>0$, choose a late even
time with coefficient below $x$ and a later even time with coefficient above
$x$. By Lemma~\ref{smooth}, each step between consecutive even times changes
the coefficient by less than $\varepsilon$ once the starting time is large.
The first crossing comes within $\varepsilon$ of $x$. Taking arbitrarily
late crossings proves the proposition.

\section{A pair of walks with alternating return rates}\label{sec:walks}

\subsection*{The lamp groups}
For $D\subset\Z_{>0}$ let $E_D=\{(i,j)\in\Z^2:i<j,\ j-i\in D\}$.
For an index set $I$, write $\Z^{(I)}$ for finitely supported integer
vectors. Give $N_D=\Z^{(\Z)}\times\Z^{(E_D)}$ the multiplication
\[
 (a,c)(b,d)=(a+b,c+d+B_D(a,b)),\qquad
 B_D(a,b)_{ij}=a_i b_j\quad ((i,j)\in E_D).
\]
Bilinearity gives associativity. The second coordinate is central, and
the quotient by it is free abelian. This proves that $N_D$ is torsion-free
and at most two-step nilpotent. Translation of all indices acts on $N_D$.
Write $H_D=N_D\rtimes\Z$, let $t$ be the positive shift, and let $a$ now
denote the single lamp at zero. Then $a_i=t^iat^{-i}$ is the lamp at $i$.
For an allowed $(i,j)$ with $i<j$, the commutator
$a_i a_j a_i^{-1}a_j^{-1}$ is the unit in the central coordinate $(i,j)$.
Thus $t,a$ generate $H_D$. A torsion element projects trivially to $\Z$
and then lies in $N_D$, so $H_D$ is torsion-free.
Our walk and its even-time return are
\[
 P_D=\tfrac12 e+\tfrac18(t+t^{-1}+a+a^{-1}),\qquad
 p_D(n)=[e]P_D^{2n}.
\]
For the estimates below the walk multiplies on the right, so a lamp step
acts at the current head position. Inversion interchanges the left and right
walks and fixes the identity; symmetry gives the same diagonal coefficients
in both conventions. Laziness gives $0\le P_D\le I$ on $\ell^2(H_D)$.

\subsection*{Two estimates at a spatial scale}
At scale $R$ let $J_R=[-2R,2R]\cap\Z$ and let $K_D(R)$ count pairs in
$E_D\cap J_R^2$. Small $K_D(R)$ makes an almost-invariant box economical.
Many allowed gaps of size at most $2R$ have the opposite effect: they give
many independent directions accessible by short words. The following
estimates quantify these two observations. Constants are absolute.

\begin{lemma}\label{spatial}
For integers $R\ge2$, $n\ge0$,
\begin{equation}\label{lower}
 p_D(n)\ge\exp\left(-C\left[ n/R^2+(R+K_D(R))\log(2R)\right]\right).
\end{equation}
If $D$ contains $k\ge1$ distinct gaps in $[1,2R]$, then
\begin{equation}\label{upper}
 p_D(n)\le \max\{8\,2^{-Rk},\,\exp(-c n/R^2)\}.
\end{equation}
\end{lemma}

\begin{proof}
For \eqref{lower}, restrict the head $s$ to $J_R$, the lamp coordinates
there to $[-M,M]$, and the allowed pair coordinates there to $[-M^2,M^2]$,
with all other coordinates zero. Multiply the indicator of the coordinate
box by the tent $f_0(s)=(2R-|s|)_+$. Denote this function by $f$.
A shift changes the head alone; its squared difference summed over $s$
is at most $4R$, whereas $\sum_s f_0(s)^2\ge R^3$.
Multiplying by $a^{\pm1}$ at position $s$ changes one lamp by one and
each affected pair coordinate by at most $M$. For the uniform box, the
fraction of tape configurations for which some move of this kind exits is
at most $C(R+K_D(R))/M$, by counting the boundary layers of the coordinate
intervals. Choose $M=\lceil C_0 R^2(R+K_D(R))\rceil$ with $C_0$ sufficiently
large. The lamp contribution to the energy is then $O(R^{-2})\|f\|_2^2$;
the shift contribution has the same bound by the tent estimate. It follows
that $\langle P_Df,f\rangle/\|f\|_2^2\ge1-C_1/R^2$.
The box has size at most
\[
 (4R+1)(2M+1)^{4R+1}(2M^2+1)^{K_D(R)} .
\]
Since $K_D(R)\le (4R+1)^2$, the logarithm of this quantity is at most
$C(R+K_D(R))\log(2R)$. Jensen's inequality for the spectral measure of
$f/\|f\|_2$ bounds its $2n$-th moment from below by the $2n$-th power of
its first moment. Every entry of $P_D^{2n}$ is at most $p_D(n)$ by
Cauchy--Schwarz, so that moment is at most $|\supp f|p_D(n)$.
This proves \eqref{lower} for large $R$. For the finitely many smaller
radii, use $p_D(n)\ge2^{-2n}$ and enlarge $C$.

For \eqref{upper}, take $0\le i<R$ and one of the $k$ selected gaps $d$.
The commutators $[a_i,a_{i+d}]$ are $m=Rk$ independent coordinate units
and have word lengths at most $L=16R+4$ in $a,t$. They generate a copy of
$\Z^m$. In a union of its left cosets, a finite set $F$ spans at most
$|F|\log_2|F|/2$ edges in the positive coordinate directions. To see this,
split different occupied cosets apart, or split one coset at a varying
coordinate by an integer cut. The edges across a cut form a matching.
If the smaller piece has relative size $u$, the induction on $|F|$
closes because
$-u\log_2u-(1-u)\log_2(1-u)\ge2u$ for $0\le u\le1/2$,
by concavity.

Suppose $1\le|F|\le V=2^{m-1}$. At least one of the $m$ directions sends
half of $F$ or more outside, by the preceding edge bound. A word for that
direction has length at most $L$; telescoping the cardinalities of symmetric
differences under translation gives a generator sending at least
$|F|/(2L)$ outside. The one-step mass exiting $F$ is therefore at least
$h|F|$ with $h=1/(16L)$.

For completeness, put
$\mathcal E(u)=\tfrac12\sum_{x,y}P_D(x,y)|u(x)-u(y)|^2$.
If $u\ge0$ is supported on at most $V$ points, integrate the exiting mass
of the superlevel sets of $u^2$. Cauchy--Schwarz gives
\[
 h\|u\|_2^2\le \tfrac12\sum_{x,y}P_D(x,y)|u(x)^2-u(y)^2|
 \le \sqrt{2\mathcal E(u)\|u\|_2^2}.
\]
For $f=P_D^j\delta_e$ and $v=\|f\|_2^2=p_D(j)\ge4/V$, use
$u=(f-v/4)_+$. Since $\sum f=1$, this $u$ is supported on at most
$4/v\le V$ points, and $\|f-u\|_2^2\le v/4$. Hence
$\mathcal E(f)\ge\mathcal E(u)\ge h^2v/8$.
Positivity and contractivity give $I-P_D^2\ge I-P_D$, so
$p_D(j+1)\le(1-h^2/8)p_D(j)$. Once $p_D(j)<4/V$, monotonicity
maintains that bound. Combining these alternatives proves \eqref{upper}.
\end{proof}

\subsection*{The two gap sets}
Let $b_j=2^{100^j}$, $h_j=b_j^7$, and choose
\[
 D_A=\bigcup_{j\ge0}[h_j,2h_j)\cap\Z,\qquad
 D_B=\{k^2:k=1,2,\dots\}.
\]
We use $A=H_{D_A}$ and $B=H_{D_B}$, and write $p=p_{D_A}$, $q=p_{D_B}$.
The square gaps supply a fixed intermediate density. The gaps of $A$ are
dense at $h_j$, but a window of polynomially greater size can still see
only the first $2h_j$ possible gaps, until it reaches the next block
at $h_{j+1}=h_j^{100}$. Table~\ref{scales} records how to place one return
time in each regime. Write $b=b_j$ throughout.

\begin{table}[ht]
\centering
\begin{tabular}{@{}llll@{}}
\toprule
Time & Walk with larger return & Box radius & Walk with smaller return
\\ \midrule
$m=2b^{420}$ & $A$ & $b^{140}$ & $B$: $b^{60}$ square gaps at $R=b^{120}$ \\
$n=2b^{28}$ & $B$ & $b^{8}$ & $A$: $b^{7}$ block gaps at $R=b^{7}$ \\
\bottomrule
\end{tabular}
\caption{The short commutators on the right force the upper bounds, while
the boxes give lower bounds for the other walk.}\label{scales}
\end{table}

For the first row, all gaps of $D_A$ up to $4b^{140}$ are below
$2b^7$, because $4b^{140}<b^{700}$. Thus
$K_{D_A}(b^{140})\le (4b^{140}+1)2b^7$.
Equation~\eqref{lower} gives $p(m)\ge\exp(-C b^{148})$.
At $R=b^{120}$ the $b^{60}$ positive squares through $R$ give
$Rk=b^{180}$. Since $m/R^2=2b^{180}$,
\eqref{upper} gives $q([\delta m])\le 8\exp(-c_\delta b^{180})$
for every fixed $\delta>0$ and all sufficiently large $j$.
For the second row at most $2b^4$ squares occur up to $4b^8$, so
$K_{D_B}(b^8)\le (4b^8+1)2b^4$ and
$q(n)\ge\exp(-C b^{13})$. In $[b^7,2b^7)$ there are $b^7$ allowed gaps,
and $n/(b^7)^2=2b^{14}$. Thus
$p([\delta n])\le8\exp(-c_\delta b^{14})$.
The inequalities $148<180$ and $13<14$ give \eqref{cross}, including its
linear prefactors.

\begin{proof}[Proof of Theorem~\ref{main}]
Apply Proposition~\ref{criterion} to these walks. Set
$G=A\times B\times\Z$ and $\alpha=\alpha_0/\|\alpha_0\|_2$, with the
coefficient $\ell^2$ norm. The coefficient of $z^0$ in \eqref{alpha} is
$(P+Q)/2$; it has nonzero coefficients at $e$ and at the shift in $A$.
Normalization gives $[e]\beta=1$ and leaves all ratios unchanged.
Equality in $|[g]\beta|\le1$ would make a right translate of $\alpha$
proportional to $\alpha$. It would preserve its nonempty finite support,
forcing $g$ to have finite order, hence $g=e$. Every signed ratio lies
in $[-1,1]$ by positivity and reality of the coefficients. Taking absolute
values on the even subsequences therefore gives precisely $[0,1]$ as
the cluster set over all times.
\end{proof}

\paragraph{Formal verification.}
Lean verifies both the negation of the original convergence statement and
a separate theorem exhibiting a normalized coefficient with every point of
$[0,1]$ as an accumulation value along even powers. Its proof uses the
signed endpoint limits, the small-step estimate and interval interpolation.
The implementation permits extra central coordinates outside $E_D$. The
walk lies in the two-generator subgroup described above. Extending a group
algebra element by zero preserves its products and all the displayed
coefficients.
\href{https://doi.org/10.5281/zenodo.24746416}{Archived paper and proofs};
\href{https://github.com/zxcipo753/torsion-free-convolution-ratios}{source
and verification instructions}.

\paragraph{Author contributions and use of AI.}
Peiwei Wu and Qian Peng prepared this paper from their solution to
MSMalekan's question. They used Codex to develop the construction and
proof, formalize and test the argument in Lean, check the literature,
and draft and revise the exposition.

\end{document}